\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,hmargin=1.12in,vmargin=0.88in]{geometry}
\usepackage{amssymb,booktabs,xcolor}
\usepackage[expansion=false]{microtype}
\definecolor{ink}{RGB}{19,67,103}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\hypersetup{pdftitle={Weighted probabilistic constructions for separating codes and general position in the hypercube},pdfauthor={Roy van Rijn}}
\DeclareMathOperator{\gp}{gp}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\title[Separating codes and general position in the hypercube]{Weighted probabilistic constructions for separating codes and general position in the hypercube}
\author{Roy van Rijn}
\subjclass[2020]{94B65, 05D40, 05C12}
\keywords{Separating code, frameproof code, general position, hypercube, bent function, constant composition}
\begin{document}
\begin{abstract}
A binary word lies between two others in the hypercube precisely when
it can be assembled by copying one of their bits at each position.
We exploit this connection with frameproof codes by sampling blocks
with fixed counts. The counts let us assign different weights to a target
and the words supplying its symbols. For general position
sets we obtain a lower limit above $0.21368717814$ bits per coordinate
using shortened bent functions and two unions of Hamming spheres.
For ternary four-frameproof codes we obtain a lower limit above
$0.05515468$ trits per coordinate. We also determine the leading
coefficient of the optimized deletion bound for separating two groups
of sizes $s$ and $\ell$ as $s$ grows with the alphabet and $\ell$
fixed. For every block length $n=o(s)$ this coefficient equals the
one-coordinate coefficient, even with arbitrary dependence inside
each block.
\end{abstract}
\maketitle

\section{When can a coalition imitate another word?}

Suppose that two binary words $x,y$ are available and we try to
reproduce a third word $z$ by copying a bit from either source at
each position. This is possible exactly when
\[
             x_i=y_i\quad\Longrightarrow\quad z_i=x_i
             \qquad(1\le i\le N).
\]
In the hypercube $Q_N$ a shortest path changes each differing
bit once. It can therefore pass through precisely the words that
can be copied in this way. Write $z\in[x,y]$ for this relation.
A code in which no two members can reproduce a third is a general
position set. Let $\gp(Q_N)$ denote its maximum possible size.

\begin{theorem}\label{main}
The lower exponential rate of general position in the hypercube satisfies
\[
 \gamma=\liminf_{N\to\infty}\frac{\log_2\gp(Q_N)}N
 \ \ge\ \frac{\log_2 \Pi_*}{126}>0.21368717814,
\]
where $\Pi_*$ is the ratio in \eqref{ratio} at the five-class choice
\eqref{trial}.
\end{theorem}

The word to be reproduced plays a different role from the two
sources. This matters even in a simple example. If both sources
have weight 7 and the target has weight 12, their supports can
intersect in at most two places. Sources of weights 7 and 12,
however, can share six ones and still reproduce a different word
of weight 7. We can make use of this asymmetry even though every word
of the final code must be safe in every role.

Here is the idea. Cut a long word into blocks and prescribe how
often each block occurs. For example, give a block $x$ a factor
$r_x$ when it supplies bits and $r_x^{-2}$ when it is the target.
Over three whole words the factors cancel exactly. On a single
block they can substantially change the cost of a failed separation.
The fixed counts cost only a polynomial factor in the number of
blocks. A reduction in the single-block cost compounds exponentially.

\subsection{Separation and rates}
Write $[q]=\{1,\ldots,q\}$ and fix integers $q,s\ge2$ and $\ell\ge1$.
A code in $[q]^N$ is
\emph{$(s,\ell)$-separating} if for any two disjoint nonempty groups
of at most $s$ and $\ell$ codewords there is a coordinate where their
sets of symbols are disjoint. Call such a coordinate a witness.
We call the first group the coalition and the second the outsiders.
For $\ell=1$ this is the usual narrow-sense $s$-frameproof condition.
The case $q=s=2$, $\ell=1$ is exactly the problem above.

Let $R_q(s,\ell)$ be the lower limit of $N^{-1}\log_q M$ for the
largest possible code size $M$. For binary \emph{cover-free} codes,
with alphabet $\{0,1\}$, require a witness with every coalition
bit zero and every outsider bit one. For one outsider this is the
disjunct matrix condition in group testing. We measure rates in
nats per coordinate in the general argument and divide by $\ln q$
to obtain alphabet symbols per coordinate. The limit in $N$ always
comes first.

\subsection{Three comparisons}
For the cube the independent fair-bit calculation gives
$\frac12\log_2(4/3)$. For the corresponding upper limit
$\overline\gamma$, Randriambololona \cite[Theorem~1]{R} proved
$\overline\gamma\ge\beta=(3/50)\log_2 11=0.207565897\ldots$,
the benchmark in \cite[p.~19]{survey}. Using all 128 inner words in
that argument gives $\overline\gamma\ge47/225=0.208888\ldots$,
as explained in Section~\ref{comparison}. Already two layers of
$Q_{20}$ beat $\beta$. Blocks of lengths 47 and 63 beat both
comparisons.

For a ternary coalition of four we obtain $R_3(4,1)>0.05515468$.
Even the best symbol distribution in the independent-entry calculation
of \cite[Remark V.1]{SWGM} gives less than $0.050078$. Here the weights
alone help, with blocks of length one.

Finally let $s$ grow with $q,\ell$ fixed. For one outsider we obtain
\[
 \liminf_{s\to\infty}s^2 R_q(s,1)
 \ \ge\ \frac{(q-1)(\ln2)^2}{\ln q}.
\]
This improves the independent-entry coefficient by a factor
$e(\ln2)^2=1.30600\ldots$. The binary coefficient is already
known from constant-weight coding \cite[Theorem~3]{SLD}.
For several outsiders the gain over \cite[Theorem~3]{Vor} comes
from counting repeated symbols exactly. In both regimes we prove a
matching upper bound \emph{on the deletion calculation} for every
sequence of block lengths $n=o(s)$. Thus the gain from correlations
in Theorem~\ref{main} raises a specific question for large coalitions.
Can blocks of length comparable to $s$ improve the leading coefficient?

\section{Deletion with different weights for the two groups}\label{method}

Take a nonempty block support $C\subseteq[q]^n$ and two positive
probability laws $u,v$ on $C$. Set $m=s+\ell$, $\alpha=\ell/m$ and
\[
 H=\sum_{x\in C}u_x^{1-\alpha}v_x^\alpha,\qquad
 P=\Prob_{u^{\otimes s}\otimes v^{\otimes\ell}}
       (\text{no witness in the block}).
\]
The draws in $P$ are independent and include repetitions. Distinct
long words can still agree in entire blocks.

\begin{theorem}\label{blockbound}
For either witness condition a lower bound on the rate in nats is
\begin{equation}\label{blockrate}
 B_n(u,v)=\frac{\ln(H^m/P)}{n(m-1)} .
\end{equation}
One may scale the two weight vectors independently without changing
the ratio, interpreting $P$ as the sum of products of weights on
failing tuples.
\end{theorem}
\begin{proof}
Scaling cancels by homogeneity. Sample each of $b$ blocks with
probability $r_x=u_x^{1-\alpha}v_x^\alpha/H$ and condition each word
on the same most probable vector of block counts. The conditioning
event has probability at least $(b+1)^{-|C|}$. In every ordered
tuple of this composition, each block occurs equally often in
every word. Multiplication of the $mb$ sampling probabilities thus
gives $H^{-mb}$ times the product of the $u$ weights on the first
$s$ words and the $v$ weights on the last $\ell$. Consequently
the conditional failure probability is at most
\[
             p_b=(b+1)^{m|C|}(P/H^m)^b.
\]
Only a positive bound needs proof. Take
$K=\lfloor(2p_b)^{-1/(m-1)}\rfloor$ independent conditioned words.
The expected number of failing ordered tuples of distinct indices
is at most $K^m p_b\le K/2$. Fix a sample meeting this bound and
discard one index per failure. At least $K/2$ indices survive.
For large $b$ there are at least $m$ survivors, so their words are
distinct. Two equal words would give a failure by placing them on
opposite sides. Smaller groups can be extended to full size, and
appending fewer than $n$ fixed symbols covers every intervening length.
\end{proof}

The proof still works if $u_x/v_x$ is constant within each class
of a partition and we fix only the class counts. Indeed, the
cancellation uses only this ratio. For the cube we need just five
counts even though the block support has more than a trillion words.

Write $B_n^*$ for the supremum of \eqref{blockrate} over supports
and laws, with the witness condition understood. Appendix~\ref{types}
shows that this supremum also gives the exact optimized exponent
from counting failing tuples in a common composition.

\subsection{When do different weights help?}
Suppose each slot has its own positive weight vector, with $H$ the
sum of the pointwise geometric means of the $m$ vectors. Replacing
the vectors within each group by their pointwise geometric mean
preserves $H$. Averaging the cost over permutations within each
group and applying the arithmetic--geometric mean inequality to
each tuple shows that the new cost is no larger. More generally, if
the symmetries of failure act transitively on the slots, averaging
over that group makes all weights equal across slots. This applies
to ordinary separation when $s=\ell$ and to perfect hashing.
The block distribution can still matter. For related uses of
Cartesian powers and restrictions on the sampling support see
\cite[Theorem~5.1 and the star example]{K} and
\cite[Lemmas 2.1 and 3.1]{YZ}.

\section{Frameproof codes}\label{frame}

For one outsider we can eliminate one of the two laws completely.
For a fixed target $z$ write $D(z)$ for the probability that $s$
independent sources of law $u$ can reproduce it. In cover-free
testing replace reproduction by coverage of its ones.

\begin{proposition}\label{outsider}
For $\ell=1$ and fixed $u$,
\begin{equation}\label{inverse}
       \max_v B_n(u,v)=\frac1n\ln\sum_{z\in C}u_zD(z)^{-1/s}.
\end{equation}
\end{proposition}
\begin{proof}
The first source can equal $z$, so $D(z)>0$. Apply H\"older to
\[
 H=\sum_z\big(u_zD(z)^{-1/s}\big)^{s/(s+1)}
             \big(v_zD(z)\big)^{1/(s+1)}.
\]
The sum of the second factors raised to $s+1$ is $P$. Equality
holds at $v_z\propto u_zD(z)^{-1-1/s}$. Substitution in
\eqref{blockrate} proves \eqref{inverse}.
\end{proof}

\subsection{One coordinate}
At length one, $D(z)=1-(1-u_z)^s$ for ordinary separation. Put
$f_s(p)=p[1-(1-p)^s]^{-1/s}$ for $p>0$ and $f_s(0)=0$.

\begin{corollary}\label{letters}
For ordinary separation,
\begin{equation}\label{single}
 R_q(s,1)\ge\frac{B_1^*}{\ln q}=
 \log_q\max_{0\le p\le1/q}\big[(q-1)f_s(p)+f_s(1-(q-1)p)\big].
\end{equation}
For binary cover-free testing the expression to maximize is
$1-p+f_s(p)$ on $[0,1]$.
\end{corollary}
\begin{proof}
In \eqref{inverse} maximize $\sum_i f_s(p_i)$ on the probability
simplex. A maximum is interior since $f_s'(0+)=+\infty$.
Writing $y=1-p$ gives
\[
 f_s'(p)=\frac{1-y^{s-1}}{(1-y^s)^{1+1/s}},\qquad
 \operatorname{sign}f_s''(p)=
 \operatorname{sign}\big[(s-1)-(s+1)y+2y^s\big].
\]
The bracket is strictly convex in $y$, positive at zero and zero
with positive derivative at one. Thus $f_s'$ first decreases and
then increases. Equal first derivatives give at most two distinct
probabilities. If two entries were strictly on the convex branch,
an opposite perturbation of them would improve the sum. Hence at
most one entry exceeds the smallest. In the cover-free case $D(0)=1$.
\end{proof}

\begin{proposition}\label{four}
The ternary rate satisfies $R_3(4,1)>0.05515468$. The optimal
one-coordinate bound with $u=v$ is $\tfrac14\log_3(81/65)<0.050078$.
\end{proposition}
\begin{proof}
Take $u=(82,82,461)/625$ in \eqref{single}. Writing $S=\sum_i f_4(u_i)$,
one obtains $1.06246705052<S<1.06246705053$ by bounding each
fourth root between consecutive multiples of $10^{-14}$ by fourth
powers. This gives $0.05515468<\log_3 S<0.05515469$. For example,
to enclose $\ln x$ for $1\le x\le3$, sum $2t^j/j$ over odd $j$
through 49 for $t=(x-1)/(x+1)$. The remaining sum is at most
$2t^{51}/(51(1-t^2))$.

With $u=v$ we instead maximize $\sum_i g(u_i)$ for $g(x)=x(1-x)^4$,
the success probability in \cite[Remark V.1]{SWGM}. The maximum
is interior since $g'(0)=1>g'(x)$ for $x>0$. As
$g''(x)=4(1-x)^2(5x-2)$ the derivative argument above again reduces
to $(x,x,1-2x)$. Now
\[
 (2/3)^4-2g(x)-g(1-2x)
 =\tfrac{2}{81}(3x-1)^2(135x^3+54x^2-33x+8)\ge0
\]
since $54x^2-33x+8>0$. Thus the uniform law attains the best
independent-entry bound.
\end{proof}

\subsection{Many sources}
Let $q$ be fixed and let $s$ grow. A letter of probability $c/s$,
$c>0$ fixed, is missed by the coalition with probability tending to
$e^{-c}$. Its contribution in excess of its mass in \eqref{single}
is therefore
\[
 f_s(c/s)-c/s=\frac{g_0(c)+o(1)}{s^2},\qquad
 g_0(c)=-c\ln(1-e^{-c}).
\]
At $c=\ln2$ this gives $(\ln2)^2/s^2$ to leading order. Give
$q-1$ letters this small probability and the remaining mass to the
last letter. Taking the logarithm proves the claimed one-outsider
lower bound. For cover-free testing make the letter 1 rare, recovering
the coefficient $\ln2$ in bits from \cite[(4)--(8)]{DVPS}.
For binary frameproof codes the list parameter in
\cite[Theorem~3]{SLD} is one.

In comparison, the best independent-entry success probability
$\sum_i p_i(1-p_i)^s$ is $(q-1+o(1))/(es)$. One letter has mass
at least $1/q$ and contributes exponentially little. Each other
term is maximized at $1/(s+1)$, a choice attainable simultaneously
as in \cite[Theorem V.1]{SWGM} for $q\le s+1$.
Taking $-1/s$ times the logarithm of the failure probability gives
the coefficient $(q-1)/e$ in nats. Section~\ref{limits} will show
that the weighted result is optimal for \eqref{blockrate} even with
arbitrary dependence inside blocks of length $o(s)$.

\section{General position in the binary cube}\label{classes}

For two sources and a binary alphabet, changing the symbol
probabilities cannot improve the fair-bit bound. Indeed,
$f_2(p)=\sqrt{p/(2-p)}$ and the derivative of
$f_2(p)+f_2(1-p)$ on $(0,1)$ has the sign of
\[
            (1-p)(1+p)^3-p(2-p)^3=(1-2p)^3 .
\]
Thus even after optimizing the outsider law, the best rate from
one coordinate is $\frac12\log_2(4/3)$ bits. We now change the
distribution \emph{within} a block.

\subsection{Two layers}
For a nonempty $C\subseteq Q_n$ put $M_C=|C|$ and let $U_C$ count
ordered $(x,y,z)\in C^3$ with $z\in[x,y]$, including repetitions.
Here the outsider is the middle word.

\begin{lemma}\label{delete}
We have $\gamma\ge(2n)^{-1}\log_2(M_C^3/U_C)$. More generally,
if $L_b$ words of length $nb$ contain at most $T_b$ ordered interval
triples, including repetitions, then
$\gamma\ge\liminf_{b\to\infty}\log_2(L_b^3/T_b)/(2nb)$.
\end{lemma}
\begin{proof}
For the first statement take both laws uniform in \eqref{blockrate}.
For the second, only a positive lower limit needs proof. Take
$K=\lfloor\sqrt{L_b^3/T_b}\rfloor$ uniform independent samples.
The three possible middles give at most $3\binom K3T_b/L_b^3\le K/2$
expected failing triples of indices. Deletion and padding as in
Section~\ref{method} give the result.
\end{proof}

\begin{proposition}\label{small}
The words of weights $7$ and $12$ in $Q_{20}$ give
\[
      \gamma\ge\frac1{40}\log_2\frac{203490^3}{26646341337630}
         >\beta .
\]
\end{proposition}
\begin{proof}
Let $A_n(i,j,k)$ count interval triples of the indicated weights, with
$k$ the weight of the middle. For supports of sizes $i,j$ meeting in
$t$ positions, the middle contains their intersection and chooses its
remaining ones from their symmetric difference. Thus
\begin{equation}\label{layers}
 A_n(i,j,k)=\binom ni\sum_{t=0}^{\min(i,j,k)}
   \binom it\binom{n-i}{j-t}\binom{i+j-2t}{k-t}.
\end{equation}
Impossible choices give zero. Substitution gives the following six
counts, with both orders included in the mixed row.
\begin{center}
\begin{tabular}{lrr}
\toprule
Endpoint weights & Middle weight 7 & Middle weight 12\\
\midrule
$7,7$ & $1\,997\,005\,510\,800$ & $25\,374\,389\,040$\\
$7,12$ or $12,7$ & $8\,086\,316\,628\,000$ & $8\,086\,316\,628\,000$\\
$12,12$ & $152\,246\,334\,240$ & $8\,299\,081\,847\,550$\\
\bottomrule
\end{tabular}
\end{center}
Their sum is $U_C=26646341337630$ and
$M_C=\binom{20}7+\binom{20}{12}=203490$.
Now $316U_C<M_C^3$ and
\[
       316^5=3150905752576>3138428376721=11^{12}.
\]
Taking logarithms and using Lemma~\ref{delete} proves the assertion.
\end{proof}

The rate in Proposition~\ref{small} is $0.20761981069\ldots$.
It improves on $\beta$ but falls short of $47/225$.

\subsection{From two layers to simultaneous distance conditions}
The two layers constrain the distance to one centre. In
Appendix~\ref{sixteen} we prescribe two possible distances to each
of sixteen centres. After fixing one bit and deleting it, the resulting
length-47 block gives $\gamma>0.20901816672$. For the strongest
bound we use 64 centres and optimize two weights per class.
One weight specifies a sampling mass, the other how strongly a word
is favoured as an endpoint relative to its use as a middle.

\begin{lemma}\label{composition}
Partition $C\subseteq Q_n$ into nonempty classes of sizes $m_i$.
Let $T_{ijk}$ count interval triples with endpoints in classes $i,j$
in that order and middle in class $k$, including repetitions. For
positive vectors $w,r$ put
\begin{equation}\label{ratio}
 Z=\sum_i m_iw_i,\qquad
 V=\sum_{i,j,k}T_{ijk}w_iw_jw_k\frac{r_i r_j}{r_k^2},\qquad
 \Pi(w,r)=Z^3/V .
\end{equation}
Then $\gamma\ge(2n)^{-1}\log_2 \Pi(w,r)$.
\end{lemma}

\begin{proof}
In Theorem~\ref{blockbound} put $s=2$, $\ell=1$ and use the
unnormalized weights $u_x=w_i r_i$, $v_x=w_i/r_i^2$ for
$x$ in class $i$. Then $H=Z$ and $P=V$.
\end{proof}

\subsection{The length-63 block}
Identify a word of length 64 with a Boolean function $f$ on $\F_2^6$.
Use the words $u\mapsto v\cdot u$ as centres and allow distances
28 and 36 to each. In other words, the Walsh sums
\[
       W_f(v)=\sum_{u\in\F_2^6}(-1)^{f(u)+u\cdot v}
\]
all have magnitude eight. Such functions are called bent.
Polujan and Pott \cite[Table IV.1]{PP} list $5\,425\,430\,528$
scalar bent functions in six variables in four extended-affine
classes. We derive the counts needed here directly.

Use squarefree polynomials over $\F_2$ for the functions.
This representation is unique since the value at a subset of
variables is the sum of the coefficients indexed by its subsets,
a triangular system with diagonal one. Use functions of degree
at most three. For each direction $v$ take the quadratic part of
$f(u+v)+f(u)$. This is a linear map of $v$, as seen by expanding
each cubic monomial. Use its ranks $3,5,6$ to define classes
$1,2,3$ respectively, discarding the quadratic functions. Require
$f(0)=0$ and delete this fixed bit, giving a block of length 63.
Fixing the bit ensures that erasure neither creates nor destroys
any interval relation.

An affine permutation of the argument followed by addition of an
affine function preserves the Walsh condition, by change of variables
in the sum. It also preserves the rank, since the maps on directions
and on quadratic forms modulo lower terms are invertible. It acts
by a cube isometry. Before shortening, each class is therefore
closed under complementation, so exactly half its words remain.
The isometries also permute the positions transitively.

\begin{proposition}\label{bent}
For this shortened block
\[
 (m_1,m_2,m_3)=(119992320,671956992,1919877120).
\]
The following entries are $T_{ijk}/23998464$. Interchanging $i,j$
leaves each entry unchanged. Diagonal rows are counted once.
\begin{center}\normalfont
\begin{tabular}{crrr}
\toprule
$ij$ & $k=1$ & $k=2$ & $k=3$\\\midrule
11&2671573295&5177774000&8901921280\\
12&8795952200&24445230320&47297550720\\
13&20489571200&52848942720&136238569600\\
22&22837898720&131535348532&260837483200\\
23&50799114240&313803628320&782463166240\\
33&121045084160&723871861440&2397863140720\\
\bottomrule
\end{tabular}
\end{center}
\end{proposition}

The enumeration is given in Appendix~\ref{enumeration}. The key
saving is geometric. Complement the middle of an interval triple
before shortening. In each of the 64 coordinates exactly one of
the three bits is exceptional. The three exceptional counts are
even and sum to 64, so one is at most 20. Rotating that word into
a prescribed slot lets us enumerate short differences and restore
all orderings with their exact multiplicities.

\subsection{Two unions of spheres}\label{shells}
First consider the three classes of Proposition~\ref{bent} alone.
Take
\begin{equation}\label{three}
 w=(422998,830999,1000000),\qquad r=(986342,995871,1000000).
\end{equation}
Substitution in \eqref{ratio} gives $Z=2529029219770368$ and
$0.21367980292<\log_2 \Pi(w,r)/126<0.21367980293$. We will see that
changing these weights can do very little. Instead we enlarge the
block while retaining the same centres.

Let $L$ be the 64 linear words restricted to the nonzero points of
$\F_2^6$. Take as class 4 all words at distance 9 from some member
of $L$, and as class 5 all words at distance 8 from some member of
$\overline L$. Different centres in $L\cup\overline L$ are at
distance 31, 32 or 63. Consequently all these spheres are disjoint.
The first three classes have distances 28 or 36 to $L$ and 35 or 27
to $\overline L$, so we have added
\[
 m_4=64\binom{63}{9}=1514732148160,\qquad
 m_5=64\binom{63}{8}=247865260608
\]
new words in the two classes respectively.

\smallskip\noindent\textit{Why a small admixture helps.}
Add class $h=4$ or 5 alone to \eqref{three} with $r_h=10^6$ and
$w_h=t/m_h$. Then $Z$ becomes $Z+t$. Write the new cost as
$V+tW_h+O(t^2)$. Only triples with one new word contribute to $W_h$.
The count below gives
\[
       0.749 < \frac{ZW_h}{3V} < 0.750 \qquad(h=4,5).
\]
Thus $\ln\Pi$ has positive right derivative at zero for either addition.
The terms involving two or three new words limit the useful mass.
We include all of them in the following calculation.

\smallskip\noindent\textit{Counting the mixed triples.}
Regard each bent word as its own centre of radius zero. The other
radii are 9 and 8. For three ordered centres $u,v,w$ let $a,b,c$
be their distances in the order $uv,uw,vw$ and put $p=(a+b+c)/2$.
There are $63-p$ constant columns. In $p-c,p-b,p-a$ columns,
respectively, just the first, second or third bit differs.
Complement each column if necessary to make its majority bit zero.
For the resulting pattern $e$ define
\[
 G_e(X,Y,Z)=\sum_{\substack{x,y,z\in\{0,1\}\\ x\ne y\ \mathrm{or}\ y=z}}
          X^{x\oplus e_1}Y^{y\oplus e_2}Z^{z\oplus e_3},
\]
where $\oplus$ denotes binary addition. The number of interval
triples from these spheres is the coefficient at the three radii in
\begin{equation}\label{spheres}
 G_{000}^{63-p}G_{100}^{p-c}G_{010}^{p-b}G_{001}^{p-a}.
\end{equation}
Indeed each exponent counts bit changes from its own centre, and
the sum runs over the six legal columns. For example, if the third
centre alone has positive radius $r$, the first two words are fixed.
The third must flip the $p-a$ disagreement bits on their agreements
and can flip any further bits on their differences, giving
$\binom a{r-p+a}$.

It remains to count the centre triples by distances. Use the
following three rules, putting the slots in the requested order.
Start with linear centres for both sphere classes. Finally replace
each distance $d$ incident with exactly one class-5 slot by $63-d$.

\begin{enumerate}
\item For two bent words in classes $i,j$ at distance $d$, take the
number of class-$j$ words at distance $d$ from the full representative
of class $i$ in Step 4 of Appendix~\ref{enumeration}. Multiply by
$2m_i(64-d)/128$ to count shortened ordered pairs, by the same marking
argument as in Step 3. Each shortened word has distances 28 and 36
to respectively 36 and 28 linear centres. Indeed $\sum_v W_f(v)=64$
since $f(0)=0$. For a pair $f,g$ the identity
\[
 \sum_v W_f(v)W_g(v)=64\sum_u(-1)^{f(u)+g(u)}=64(64-2d)
\]
follows by character orthogonality. Hence the signs differ at $d$
frequencies. Of these, $d/2$ have each ordering of the unequal
signs. The two distances are both 28 at $36-d/2$ centres and both
36 at $28-d/2$ centres.
\item For one bent word choose the two linear centres independently
from its lists of sizes 36 and 28. Within either list of size $s$
there are $s$ equal pairs and $s(s-1)$ different ordered pairs.
Across lists all pairs are different. Their mutual distance is zero
for equal centres and 32 otherwise. Multiply by the bent class size.
\item For three linear centres the counts are 64 for all equal,
$64\cdot63$ for each specified equal pair with a different third,
and $64\cdot63\cdot62$ for all different. Again unequal indices give
distance 32.
\end{enumerate}

The distance histogram and a worked example are in
Appendix~\ref{histogram}.
For each distance triple multiply its count by the coefficient in
\eqref{spheres}, obtainable by multiplying one column at a time and
discarding powers above the radii. Together with Proposition~\ref{bent}
this gives all 125 entries. Two entries illustrating the effect of the middle are
\[
 T_{334}=17942918213279133204480,\qquad
 T_{433}=41342740899381494415360,
\]
and the full table sums to $12017617171428112281628402180096$.
For the derivative test above, sum the terms of \eqref{ratio} with
exactly one index $h$ using $w_h=1/m_h$ to obtain $W_h$.

\begin{proof}[Proof of Theorem~\ref{main}]
Use the entries of Proposition~\ref{bent} and Section~\ref{shells} in
Lemma~\ref{composition}. Take
\begin{equation}\label{trial}
 \begin{aligned}
 w&=(42254700000,83091300000,10^{11},199585,302377),\\
 r&=(986359,995878,1000000,822350,858479).
 \end{aligned}
\end{equation}
This gives $Z=253268998062970978816$. Substituting in \eqref{ratio}
and using the logarithm calculation of Appendix~\ref{sixteen} gives
$0.21368717814<\log_2 \Pi_*/126<0.21368717815$.
\end{proof}

\subsection{How much can the weights improve?}
\begin{proposition}\label{ceiling}
Fix either the three classes of Proposition~\ref{bent} or the five
classes of Section~\ref{shells}. Let $\Pi_0$ be the ratio at
\eqref{three} or \eqref{trial}, respectively. For all positive
vectors $w,r$ on the same classes,
\[
 \Pi(w,r)\le B=\Pi_0(1+10^{-11}).
\]
In the two cases $\log_2 B/126$ is below $0.21367980293$ and
$0.21368717815$, respectively.
\end{proposition}

The proof in Appendix~\ref{cert} optimizes the middle weights by
the same H\"older inequality as \eqref{inverse}, then certifies an
upper bound on the remaining simplex. In particular the five-class
trial beats every choice of weights on the three bent classes alone.
Neither ceiling bounds the unrestricted rate $\gamma$.

\subsection{Comparison with concatenation}\label{comparison}

Randriambololona \cite[pp.~3--4]{R} takes 121 of the 128 words
of a once-shortened Nordstrom--Robinson code of length 15. Its
nonzero distances are $6,8,10$, so $10<6+6$ excludes a third
word on any interval. Using the full alphabet gives the following
consequence of the same method.

Write $A(q)$ for the limsup of the maximum number of rational
points divided by the genus of a curve over $\F_q$ as the genus
tends to infinity. Bassa, Beelen, Garcia and Stichtenoth
\cite[Theorem~1.2]{BBGS} with the coprime split $7=3+4$ over
the base field of order two give
\[
             A(128)\ge 2(1/7+1/15)^{-1}=105/11>4 .
\]
Thus \cite[Theorem~2]{R} gives linear intersecting codes over
$\F_{128}$ with asymptotic rate at least
$(1-11/105)/2=47/105$. In such a code any two nonzero words have
intersecting supports. For three distinct outer words $x,y,z$,
some position therefore has both $x-z$ and $y-z$ nonzero.
Replacing symbols by the 128 inner words separates the middle there,
whether the endpoints have equal or unequal symbols. Hence
$\overline\gamma\ge(7/15)(47/105)=47/225$.

This comparison uses an asymptotic sequence of lengths. Theorem~\ref{main}
holds for the lower limit and uses no algebraic geometry. It gives
existence by sampling, with no assertion of an efficient deterministic
construction or of equality of the two limits.

\section{Several outsiders}\label{multiple}

When $\ell\ge2$ an outsider may share a symbol with another
outsider. To see the effect, take $q=3$, $\ell=2$ and let two
symbols each have probability $c/s$, the rest going to the third.
The chance that both outsiders use the \emph{same} rare symbol
and all the sources avoid it is $2(c/s)^2(1-c/s)^s$. For different
rare symbols the corresponding expression is $2(c/s)^2(1-2c/s)^s$.
The two terms have the same order, but their limiting coefficients
differ by a factor $e^c$.

For a tuple $I=(i_1,\ldots,i_\ell)$ write $A(I)$ for the set of its
distinct letters. Define, with $h=q-1$,
\begin{equation}\label{constant}
 C_{q,\ell}=\max_{c_1,\ldots,c_h\ge0}
       \sum_{I\in[h]^\ell}
       \left(\prod_{j=1}^\ell c_{i_j}\right)
       \exp\left(-\sum_{i\in A(I)}c_i\right).
\end{equation}
The maximum exists. Each term is a product of functions
$c^d e^{-c}$ for the positive multiplicities $d$. It extends
continuously to $[0,\infty]^h$, and replacing infinite entries by
zero preserves the objective.

\begin{proposition}\label{many}
For fixed $q$ and $\ell\ge2$,
\[
       \liminf_{s\to\infty}s^{\ell+1}R_q(s,\ell)
        \ge C_{q,\ell}/\ln q.
\]
For binary cover-free testing replace $C_{q,\ell}$ by $(\ell/e)^\ell$.
Both coefficients in nats are attained by the independent-entry
deletion calculation to leading order.
\end{proposition}
\begin{proof}
At one coordinate with law $p$, the probability of a witness is
\begin{equation}\label{success}
 \sum_{I\in[q]^\ell}
 \left(\prod_{j=1}^\ell p_{i_j}\right)
 \left(1-\sum_{i\in A(I)}p_i\right)^s.
\end{equation}
Label a most frequent symbol $q$. The sum of terms with this symbol
is at most $(1-1/q)^s$. For all other terms put $c_i=sp_i$ and
use $1-x\le e^{-x}$. After multiplication by $s^\ell$, these terms
sum to at most $C_{q,\ell}$. Conversely any fixed $c$ in
\eqref{constant} gives the corresponding limit by assigning
$p_i=c_i/s$ for $i<q$ and the remaining mass to $q$. For cover-free
testing the exact probability is $p^\ell(1-p)^s$, maximized at
$p=\ell/(s+\ell)$. In each case use $u=v$ in \eqref{blockrate}
and $-\ln(1-x)\sim x$ at zero.
\end{proof}

Vorob'ev \cite[Theorem~3, (13) and (20)--(22)]{Vor} uses the bound
$|A(I)|\le\ell$ when all the outsiders choose rare symbols of equal
mass. Taking all $c_i=1$ in \eqref{constant} already gives strictly
more than his coefficient $(q-1)^\ell e^{-\ell}$ in nats. Every term
is at least $e^{-\ell}$ and tuples with a repeated letter give more.

\begin{corollary}\label{pair}
For a pair of outsiders and $h=q-1$,
\[
 C_{q,2}=h c^2\big(e^{-c}+(h-1)e^{-2c}\big),\quad
 2-c=2(h-1)(c-1)e^{-c},\quad 1<c\le2 .
\]
In particular $C_{3,2}>1.2493>2.30\cdot4/e^2$.
\end{corollary}
\begin{proof}
The objective is $\sum_i c_i^2e^{-c_i}
+2\sum_{i<j}c_i c_j e^{-c_i-c_j}$. A zero entry can be increased
profitably. For $h=1$ the optimum has $c=2$. Otherwise the partial
derivative has the sign of
\[
 c_i(2-c_i)+2(1-c_i)\sum_{j\ne i}c_j e^{-c_j},
\]
so every maximizing entry lies in $(1,2)$. At a critical point
$c_i(2-c_i)/(2(c_i-1))+c_i e^{-c_i}$ is independent of $i$.
This function is strictly decreasing there, so all entries agree.
The equation has a unique solution since its left side decreases
and its right side is nondecreasing on $[1,2]$. For $h=2$ even
the trial $c=7/4$ gives the asserted inequalities. To check them,
bound $e^x$ for $0\le x\le4$ by its degree-30 Taylor sum with
remainder between zero and $x^{31}/(31!(1-x/32))$.
\end{proof}

\section{Limits of the method for growing coalitions}\label{limits}

The cube constructions exploit correlations inside a block. We now
allow arbitrary such correlations and ask how long a block has to
be to improve the leading coefficient. In this section $n=n(s)$,
with $1\le n=o(s)$. Every supremum $B_n^*$ uses the parameters at
that $s$, and the underlying code length still tends to infinity
first. We first prove the estimate that controls the effect of
dependence inside a block.

\begin{lemma}\label{retention}
For $s$ independent draws with the same law, consider $n\le s$
sets of individual outcomes with probabilities $p_1,\ldots,p_n$.
The probability of hitting every set at least once is at least
\begin{equation}\label{retained}
              \prod_{j=1}^n[1-(1-p_j)^{s-j+1}].
\end{equation}
\end{lemma}
\begin{proof}
A zero probability gives a trivial bound. Suppose $E$ is the event
of hitting the first $j-1$ sets and $A$ the next set, of probability
$p<1$. Generate draws conditional on all missing $A$. At each
position independently replace the draw with probability $p$ by
a fresh one conditional on $A$. This restores the original product
law. In a sample satisfying $E$ select at most $j-1$ positions
witnessing it. They all survive with probability at least $(1-p)^{j-1}$.
Thus
\[
 \Prob(E)\ge (1-p)^{j-1}\Prob(E\mid\text{all miss }A).
\]
By Bayes' formula the conditional probability of missing $A$ given
$E$ is at most $(1-p)^{s-j+1}$. Multiply the successive conditional
hit probabilities, taking a sure hit when $p=1$.
\end{proof}

\subsection{One outsider}
The loss of at most $n-1$ draws in \eqref{retained} is small compared
with $s$. We need this observation even for targets whose individual
symbols are extremely rare, since \eqref{inverse} involves an inverse
power of the failure probability.

\begin{theorem}\label{singlelimit}
For fixed $q$ and $\ell=1$,
\[
 \lim_{s\to\infty} s^2 B_n^*=(q-1)(\ln2)^2.
\]
The binary cover-free limit is $(\ln2)^2$.
\end{theorem}
\begin{proof}
Given $z$ in the support of $u$, let $p_j(z)$ be the marginal
probability of matching $z_j$ at position $j$ in a single draw.
For cover-free testing put $p_j(z)=1$ at $z_j=0$. Failure against
$z$ means hitting all these sets. Put $k=s-n+1$, $d(p)=1-(1-p)^k$.
By Lemma~\ref{retention} and H\"older, for any fixed $a>0$,
\begin{equation}\label{moment}
 \E_u D(z)^{-a/s}\le
 \prod_{j=1}^n\left(\E_u d(p_j(z))^{-an/s}\right)^{1/n}.
\end{equation}
Here $z$ itself has law $u$. Put $t=an/s$ and
$L(x)=-\ln(1-e^{-x})$. A letter of probability $p>0$ contributes
an excess over its mass of at most
\[
 p(d(p)^{-t}-1)\le\frac{t}{k}\phi_t(kp),\qquad
 \phi_t(x)=x\frac{\exp(tL(x))-1}{t}.
\]
As $t\downarrow0$, $\phi_t$ converges uniformly on $x>0$ to
$g_0(x)=xL(x)$. Indeed convergence on compact subintervals is
uniform, and $xL(x)\exp(L(x)/2)$ bounds $\phi_t$ for $t\le1/2$
and tends to zero at both ends. The maximum of $g_0$ is $(\ln2)^2$
at $\ln2$. To see this put $y=e^{-x}$. The function
$\ln y\ln(1-y)$ is symmetric and increasing up to $1/2$, since
$(1-y)\ln(1-y)-y\ln y$ is concave on $(0,1/2)$ and vanishes at
both ends of that interval.

In each marginal one letter has probability at least $1/q$ and
contributes $o(t/k)$. In cover-free testing only the letter 1 can
contribute at all. Thus uniformly in $u$,
\begin{equation}\label{uniform}
 \E_u D(z)^{-a/s}\le
 1+(q-1)\frac{an}{sk}\big((\ln2)^2+o(1)\big).
\end{equation}
Use $a=1$ in \eqref{inverse}, with $\ln(1+x)\le x$ and $k\sim s$.
For the matching lower bound use the rare letters in
Section~\ref{frame}. Product laws across the $n$ positions preserve
the one-coordinate value of \eqref{blockrate} exactly.
\end{proof}

\begin{corollary}\label{growing}
For ordinary separation with $\ell=1$ and $q/s\to\rho\in(0,\infty)$,
\[
       \lim_{s\to\infty}s B_n^*
          =\rho\,g_0(\min\{\ln2,1/\rho\}).
\]
\end{corollary}
\begin{proof}
Continue $g_0$ constantly after its maximum and set $g_0(0)=0$
for this argument. The resulting function is concave since
$g_0''(x)=((x-2)e^x+2)/(e^x-1)^2<0$ up to $\ln2$.
In \eqref{moment} take $a=1$ and average the uniform bound on
$\phi_t(kp)$ over all $q$ letters, including zero masses by
continuity. Jensen's inequality gives at most
$g_0(\min\{\ln2,k/q\})+o(1)$ for this average. Multiply by $qt/k$,
then divide by $n$ and multiply by $s$ as in the preceding proof.
For $\rho<1/\ln2$ use $q-1$ letters of mass $(\ln2)/s$.
Otherwise take uniform letters, giving $sB_n$ after optimizing the
outsider law equal to $-\ln(1-(1-1/q)^s)$ for product blocks.
\end{proof}

\subsection{Two or more outsiders}
Here the main issue is that an optimized law for the outsiders could
concentrate on blocks that are almost never drawn by the coalition.
We will first bound the probability of failure from below by a
constant and then show that the two laws agree to leading order
even on rare blocks.

\begin{theorem}\label{grouplimit}
For fixed $q$ and $\ell\ge2$,
\[
       \lim_{s\to\infty}s^{\ell+1}B_n^*=C_{q,\ell}.
\]
For binary cover-free testing the limit is $(\ell/e)^\ell$.
\end{theorem}
\begin{proof}
The independent-entry lower bound of Proposition~\ref{many}
extends to product blocks. For the upper bound fix the support
and $u$. Maximize $H^m/P$ over the closed simplex of $v$ on this
support. Failure is possible for every tuple of outsiders since
the coalition can match its first member, so $P>0$. The maximum
is interior since giving a missing entry mass $\epsilon$ gains
order $\epsilon^\alpha$ in $H$ and changes $P$ by at most order
$\epsilon$. Also $H^m\ge P$ at the maximum by comparison with $v=u$.

\smallskip\noindent\textit{Conditioning on failure.}
Write $U=u^{\otimes\ell}$, $V=v^{\otimes\ell}$. Let $D_\ell$
be the failure probability conditional on the tuple of outsiders.
It is at least $D(z)$ for any one member $z$ of the tuple.
By \eqref{uniform} with $a=\ell$,
\[
             1\le Z=\E_U D_\ell^{-\ell/s}\le1+O(n/s^2).
\]
Define laws $W=U D_\ell^{-\ell/s}/Z$ and $Q=V D_\ell/P$.
The exponents of $D_\ell$ cancel, giving
\[
 \sum W^{1-\alpha}Q^\alpha
       =\frac{H^\ell}{Z^{1-\alpha}P^\alpha}\ge Z^{-(1-\alpha)} .
\]
For $\alpha\le1/2$, as holds eventually, the summands are at most
$(1-2\alpha)W+2\alpha\sqrt{WQ}$ by the arithmetic--geometric
mean inequality. Hence
\[
 \alpha\sum(\sqrt W-\sqrt Q)^2
 \le 1-Z^{-(1-\alpha)}=O(n/s^2).
\]
By Cauchy--Schwarz $\sum|W-Q|=O(\sqrt{n/s})=o(1)$.
Also $\sum|W-U|\le 2(Z-1)$ since $D_\ell^{-\ell/s}\ge1$.

\smallskip\noindent\textit{A lower bound on failure.}
Take $T=\{z:D(z)\ge1/2\}$. By the one-outsider independent-entry
estimate in Section~\ref{frame} and a union bound over the $n$
coordinates, $u(T^c)\le2\E_u(1-D)=O(n/s)$. Consequently
$Q(T^\ell)=1-o(1)$. Now
\[
       \tfrac12 v(T)\le P,\qquad (1-o(1))P\le v(T)^\ell .
\]
The first inequality uses just the first outsider, the second the
definition of $Q$. Since $\ell\ge2$ and $v(T)>0$, both $v(T)$ and
$P$ are bounded below by positive constants. Given a fixed first
outsider $z$, let $D_v(z)$ average $D_\ell$ over the remaining
$\ell-1$ outsiders drawn from $v$. By looking at the second outsider,
$D_v(z)\ge\E_v D\ge v(T)/2$.

\smallskip\noindent\textit{Stationarity.}
Differentiate $m\ln H-\ln P$ in $v$. The multiplier for the sum
constraint is zero by homogeneity. The derivative of $P$ in $v_z$
is $\ell D_v(z)$ by symmetry, so
\[
       \frac{v_z}{u_z}
       =\left(\frac{P}{H D_v(z)}\right)^{1/(1-\alpha)}.
\]
Since $H\ge P^{1/m}$ this ratio is uniformly bounded. Even with $z$
fixed, success requires separating the other $\ell-1$ outsiders.
Replacing their laws by $u$ therefore costs at most a constant
factor in the probability upper bound. Applying \eqref{success}
with $\ell-1$ outsiders at each coordinate, or the corresponding
cover-free probability, gives
$1-D_v(z)=O(n/s^{\ell-1})=o(1)$ uniformly. This forces $P,H\to1$
and then $v_z/u_z=1+o(1)$ uniformly.

Finally a union bound with all $\ell$ outsiders gives
$1-P\le(C_{q,\ell}+o(1))n/s^\ell$, with the indicated replacement
for cover-free testing. Since $H\le1$, equation \eqref{blockrate}
gives the desired upper bound. All estimates are uniform in the
support and its positive law.
\end{proof}

For example, even exact common-weight counting at $n=1$ for binary
cover-free codes with fixed $\ell\ge2$ gives only
$((\ell/e)^\ell+o(1))/s^{\ell+1}$ in nats after deletion, by
Appendix~\ref{types}. The extra factor $\ln s$ in
\cite[Theorem~4, (26)]{DVPS} cannot arise from this calculation.
The authors' correction \cite{erratum} identifies an error in (69)
and leaves Theorems 2, 4 and 5 there unproved. Our result places
no such restriction on codes obtained by other means.

The two uses of a block now give different conclusions. For a fixed
pair of sources, the cube calculation strictly improves on every
one-coordinate choice. As $s$ grows, retaining witnesses costs at
most $n-1$ of the $s$ draws. This is precisely where the proof
needs $n=o(s)$. It leaves open whether blocks of length proportional
to $s$ can give a larger leading coefficient.

\appendix
\section{The exponent for a common composition}\label{types}

Theorem~\ref{blockbound} uses a convenient choice of composition.
Here we check how much could be gained by counting failures exactly
for any choice of the common counts.

\begin{proposition}\label{entropy}
Fix $q,n,s,\ell$ and a block support. Let $F(r)$ denote the largest
entropy of a law on failing block tuples with every marginal $r$.
If the common empirical distribution of the $b$ blocks tends to $r$,
the failure probability $p_b'$ for $m$ independent uniform words of
that composition satisfies
\[
 \lim_{b\to\infty}\frac{-\ln p_b'}{bn(m-1)}
       =\frac{m\mathcal H(r)-F(r)}{n(m-1)}
\]
where $\mathcal H$ denotes entropy in nats. The supremum over limiting
compositions and supports is $B_n^*$ for either witness condition.
\end{proposition}
\begin{proof}
Multinomial counts give the single-word log size $b\mathcal H(r)+o(b)$.
The log number of failing tuples is $bF(r)+o(b)$. For the upper
estimate use the polynomial number of joint types and compactness of
their limits. For the lower estimate approximate a maximizing joint law
on the support of $r$ by rational laws with all marginals equal to one
another. This is possible by writing a point of the polytope defined
by these rational constraints as a convex combination of rational
vertices. For any $\epsilon>0$ choose the approximation so close
that its marginal times $1-\epsilon$ is strictly below $r$ on its
support. Repeat the integer table to fill as many positions as
possible up to $(1-\epsilon)b$. For large $b$ the unfilled counts
are nonnegative and common to all slots. Fill them with diagonal
tuples, which always fail. Letting $\epsilon$ decrease to zero and
using continuity of entropy proves the lower estimate, even when
some limiting masses vanish.

Restrict to the positive support of $r$. There is a feasible law
positive on every failing tuple. Start with the diagonal law $r$ and
mix in a sufficiently small amount of the uniform law on all failing
tuples. Correct a surplus at $x$ and deficit at $y$ in a single
marginal by moving diagonal mass from $(x,\ldots,x)$ to a tuple
changing only that slot to $y$. This is a failure whenever another
slot on that side remains at $x$. If $\ell=1$, first correct the
outsider by changing it together with one coalition member to $y$,
then correct all coalition slots individually. All moves together
cost at most a constant times the mixture mass, so the positive
diagonal reserve suffices.

The entropy maximizer is therefore positive by the infinite one-sided
entropy derivative at zero. Its log probabilities are sums of functions
of individual slots, since at a maximum the gradient is in the row
span of the marginal constraints. By uniqueness and symmetry one can
average these functions within each group. Exponentiating and
normalizing shows that the maximizer is the product of some laws
$u,v$ on the two groups conditioned on failure. Consequently
\[
 F(r)=\ln P-s\sum_x r_x\ln u_x-\ell\sum_x r_x\ln v_x .
\]
The right side is an upper bound for $F(r)$ for arbitrary $u,v$ by
nonnegativity of relative entropy. Thus $m\mathcal H(r)-F(r)$ is the
supremum over $u,v$ of
$m\mathcal H(r)+\sum_x r_x\ln(u_x^s v_x^\ell)-\ln P$.
Maximizing also over $r$ gives $m\ln H-\ln P$ by the same entropy
inequality, attained for fixed weights by the sampling law in
Section~\ref{method}.
\end{proof}

\section{Sixteen simultaneous pairs of layers}\label{sixteen}

For a nonempty $C\subseteq Q_n$ fix $h:C\to\Z$. For $r>0$ define
\[
 V_C(r)=\sum_{\substack{x,y,z\in C\\z\in[x,y]}}
                     r^{h(x)+h(y)-2h(z)}.
\]
At $r=1$ this gives $U_C$. To use $r\ne1$, the key is to make
every relevant product of weights exactly one.

\begin{lemma}\label{weight}
For every such $h$ and $r$,
$\gamma\ge(2n)^{-1}\log_2(M_C^3/V_C(r))$.
\end{lemma}
\begin{proof}
In $C^b$ retain a largest class of words with the same sum of $h$
over their $b$ blocks. Its size is at least
$M_C^b/(1+b(\max h-\min h))$. On a triple from this class the sum
of the exponents is zero. Summing the positive weights over all
interval triples of $C^b$ therefore bounds the number in the class
by $V_C(r)^b$. Apply Lemma~\ref{delete} when $V_C(r)<M_C^3$,
since the polynomial loss contributes zero to the rate. Otherwise
the conclusion follows from $\gamma\ge0$.
\end{proof}

\subsection*{Sixteen centres}
Index sixteen blocks of three coordinates by $a\in\F_2^4$.
For each $b\in\F_2^4$ use the centre with all three bits of block $a$
equal to $a\cdot b$ over $\F_2$. Keep the words at distance either
20 or 28 from every centre, allowing the choice to depend on the
centre. Require the first bit of block $0$ to be zero and delete
that bit. This gives our set $C\subseteq Q_{47}$. We take $h$ to be
the weight in the two surviving positions of block $0$.

Here is why these distances are convenient. Write $w_a$ for the
weight of block $a$ before deletion, $s_a=3-2w_a$ and
$H_{ba}=(-1)^{a\cdot b}$. Then $(Hs)_b$ equals 48 minus twice
the distance to centre $b$. The target values are $\pm8$.
Orthogonality gives $H^2=16I$, so all possible weight profiles
are obtained by taking
\begin{equation}\label{w}
       e\in\{-1,1\}^{16},\qquad w_a=(6-(He)_a)/4
\end{equation}
and retaining precisely integral entries with $0\le w_a\le n_a$,
where $n_0=2$ and $n_a=3$ otherwise. Conversely every choice of
supports of these sizes gives an allowed word, since the deleted
zero contributes no weight. Thus even the shortened profiles can
be generated from only $2^{16}$ sign vectors.

\begin{proposition}\label{count}
The set $C$ has size $423263232$. In increasing order of $d$ the
coefficients of $V_C$ are
\[
\begin{array}{r@{\qquad}r}
\toprule
 d &[r^d]V_C\\ \midrule
 -2&11\,342\,488\,435\,149\,392\,640\\
 -1&20\,472\,912\,882\,442\,460\,160\\
  0&29\,247\,773\,592\,317\,575\,680\\
  1&20\,176\,939\,189\,438\,940\,160\\
  2&11\,079\,602\,433\,175\,207\,680\\
\bottomrule
\end{array}
\]
All other coefficients vanish.
\end{proposition}

\begin{proof}[Finite calculation]
Let $\mathcal P$ be the profiles in \eqref{w}. We use the exact sums
\begin{align}
 M_C&=\sum_{x\in\mathcal P}\prod_a\binom{n_a}{x_a},\nonumber\\
 V_C(r)&=\sum_{x,y,z\in\mathcal P}r^{x_0+y_0-2z_0}
             \prod_a A_{n_a}(x_a,y_a,z_a).\label{sum}
\end{align}
Indeed for fixed profiles each block can be filled independently.
Each surviving bit in block zero contributes $-1,0$ or $1$ to the
exponent. For an alternative way of evaluating the local factors,
$A_n(i,j,k)$ is the coefficient of $X^iY^jZ^k$ in
\[
                   (1+X+XZ+Y+YZ+XYZ)^n
\]
by listing the six allowed triples at one bit.

We describe the full enumeration for \eqref{sum}. Use the following
moves simultaneously on all three profiles.
\begin{enumerate}
\item Permute the blocks by adding one coordinate of the index to
a different coordinate over $\F_2$.
\item For one coordinate of the index, complement all blocks where
that coordinate is one. On such blocks replace $w_a$ by $3-w_a$.
\end{enumerate}
The first moves act by invertible linear changes, permuting the
centres by the inverse transpose. The second translate the centre
labels. Both fix block zero pointwise, preserve the interval relation
and leave the exponent unchanged. Hence the inner sum over $y,z$
is constant on each orbit of $x$.

Of the $65536$ choices in \eqref{w}, $11648$ survive. Closing a
remaining profile under the moves until no new image appears, then
removing that orbit and repeating, gives the following partition.
The entries in a row are written in order of binary indices $0$ to $15$.
\begin{center}
\begin{tabular}{crr}
\toprule
First profile & Orbit size & Words per profile\\
\midrule
\texttt{0002022202222220} & 2688 & $3^{10}$\\
\texttt{1001013203121221} & 4480 & $2\cdot3^9$\\
\texttt{2000022202220222} & 4480 & $3^9$\\
\bottomrule
\end{tabular}
\end{center}
For each displayed $x$ and each $y\in\mathcal P$, start with
$Z=\mathcal P$ and for each $a$ intersect $Z$ with
\[
 \bigcup_{k:\ A_{n_a}(x_a,y_a,k)>0}\{z\in\mathcal P:z_a=k\}.
\]
This removes exactly the zero products. For each remaining $z$,
add the product in \eqref{sum} times the orbit size to the entry
indexed by $x_0+y_0-2z_0$. Initializing all entries at zero yields
the displayed coefficients. The accompanying program implements
these intersections as bit sets and uses integer arithmetic throughout.
\end{proof}

\begin{proposition}\label{fortyseven}
The length-47 construction gives
\[
 \gamma\ge\frac{1}{94}\log_2
 \frac{423263232^3\cdot56180}{5186376144441519575093847}>0.20901816672 .
\]
\end{proposition}
\begin{proof}
The coefficients sum to $92319716532523576320$. Thus even at $r=1$
Lemma~\ref{delete} gives a rate of $0.20901773607\ldots$.
In particular $M_C^{675}>2^{94\cdot47}U_C^{225}$, which already
proves $\gamma>47/225$. The negative derivative at 1 suggests
increasing $r$ slightly. Direct substitution gives
\[
      V_C(160/159)=\frac{5186376144441519575093847}{56180}<V_C(1).
\]
Lemma~\ref{weight} proves the result. For clarity, the decimal bounds
can be certified by normalizing $M_C^3/V_C(r)$ to $2^j u$ with
$1\le u<2$ and squaring $u$ successively. Output a binary digit one
and divide the square by two if it is at least two, otherwise output
zero and keep the square. These are the fractional digits of the
base-two logarithm. Rounding outwards to multiples of $2^{-128}$
settles all 48 comparisons in the supplement and puts the weighted
rate strictly between $0.20901816672$ and $0.20901816673$.
\end{proof}

\section{Enumerating the shortened bent classes}\label{enumeration}

\begin{proof}[Proof of Proposition~\ref{bent}]
We describe the enumeration in four steps. The first two generate
the words and reduce the choice of a middle. The last two avoid
enumerating all pairs of endpoints.

\smallskip\noindent\textit{1. Two halves.}
Restrict the sixth variable to zero and one to get functions $f_0,f_1$
on five variables. Their Walsh sums must have complementary supports
and take values $0,\pm8$ since their sum and difference must be
$\pm8$ at each frequency. The converse follows by the same calculation.

Generate every five-variable polynomial of degree at most three by
taking all $2^{20}$ subsets of the ten quadratic and ten cubic
monomials and then adding the 64 affine functions. Test the Walsh
sums before the affine additions, translating their supports by
the added linear form. The constant term can only change their signs.
Collect the passing halves by the support of the transform. This
gives $14\,054\,656$ halves in $36\,518$ lists, each of size at most
896. Pair each list with the list of complementary support in both
orders and take the Cartesian products. Every full word occurs once
because its two halves are determined.

In each product the halves have identical cubic parts, as checked
on the lists. Indeed the full polynomial is $f_0+t(f_0+f_1)$
with $t$ the sixth variable. Its cubic coefficients are those of
$f_0$ and the differences of the quadratic coefficients of the halves.
For each of the $2^{20}$ possible cubic parts count the directions
with zero quadratic difference. A kernel of size $2^{6-j}$ gives
rank $j$. The rank-zero count is $1\,777\,664$ and the positive-rank
counts are $2m_i$, with no further ranks encountered.

\smallskip\noindent\textit{2. Fixing the middle.}
In the table, bit $u$ of each hexadecimal integer is the value at
the point with binary index $u$, starting at bit zero. The near
count includes the representative itself and all ranks at distance
at most 20. The final column counts orbits of nonzero near differences.
\begin{center}
\begin{tabular}{ccrrr}
\toprule
Class&Representative $z$&Stabilizer order&Near&Orbits\\\midrule
1&\texttt{693c5af066ccaa00}&688128&15622869&97\\
2&\texttt{5a963cf066ccaa00}&122880&15733077&279\\
3&\texttt{5a963c66f0ccaa00}&43008&15617173&523\\
\bottomrule
\end{tabular}
\end{center}
For each representative enumerate the affine permutations $p(u)=a+Lu$
for which $z(p(u))+z(u)$ is affine, the unique correction fixing $z$.
Choose $a$ freely and each column of $L$ outside the span of earlier
columns. The correction at zero and the chosen basis vectors
determines it on their span. Reject an extension if the forced values
disagree anywhere on the new coset. This tests each permissible
permutation once. The representatives pass the class tests, and the
stabilizer orders in the table times $2m_i$ equal
$128\cdot64\prod_{j=0}^5(64-2^j)$, the full group order.
Thus each full class is one orbit. It suffices to count at each
listed $z$ and multiply by the corresponding full class size.

\smallskip\noindent\textit{3. A short difference.}
Before shortening, write an interval triple as $(x,y,\bar z)$
by complementing the middle. At every coordinate exactly one of
these three words differs from the other two. Indeed the forbidden
case $x_i=y_i\ne z_i$ would make all three new bits equal.
The numbers of coordinates where the exceptional word is first,
second or third are respectively
\[
        (\ell,h,d)=(d_H(y,z),\,d_H(x,z),\,64-h-\ell).
\]
In particular $d$ counts original all-equal coordinates.
All three numbers are even since the zero centre forces the
original weights to be 28 or 36. Hence their minimum is at most 20.
Cyclically rotating the three words preserves the condition, and
complementing the new last word restores an interval triple.
The individual class labels rotate with the words.

Count only triples with $h\le\ell,d$. If the minimum occurs $t$
times, accumulate all three cyclic rotations with weight $6/t$
each. Divide the resulting counts by six. For each ordered output
triple, exactly $t$ inverse rotations put a minimum in the second
slot. This argument counts rotations with multiplicity even when
words coincide. For example, when $x=z$ and $y$ differs from $z$
in 16 positions the list is $(16,0,48)$, so there is exactly one
eligible inverse rotation. When all three agree it is $(0,0,64)$
and the multiplier drops from six to three.

For any rotation let $d'$ be the new third count. Multiply the
contribution by $d'/128$ for shortening. To see this, marking
one position where all three original bits agree gives $d'$ choices.
Each position is equally represented by transitivity, and exactly
half the agreements there are zeros by simultaneous complementation.
This is an averaging identity on the complete count, so it applies
after restoring all choices of the middle.

\smallskip\noindent\textit{4. Completing the intervals.}
For each $z$ list all $x$ with $h\le20$ during the Cartesian product
traversal. The case $x=z$ uses the distance histogram of every $y$
to $z$ by class. For nonzero $x+z$, take the first unvisited difference
and mark its distinct images under the stabilizer in Step 2. On
differences only the permutation of positions remains. Repeating
this operation gives the last column of the table. Use one difference
per orbit, multiplying by its orbit size. Rank-zero words are omitted
from the triple sums.

For each selected difference and each pair of lists in Step 1, keep
precisely the halves of $y$ agreeing with $z$ on the support of the
difference in that half. This enforces
$\operatorname{supp}(x+z)\cap\operatorname{supp}(y+z)=\varnothing$,
exactly the original interval condition. Loop over the surviving
Cartesian product, retaining $h\le\ell,d$, and accumulate as in Step 3.
For original classes $i,j,k$ the contributions to entries $ijk,jki,kij$
are proportional to $d,\ell,h$ respectively. This yields the displayed
table with $\sum_{ijk}T_{ijk}=157168473449103986688$.

For a fixed difference there are fewer than $2^{33}$ choices of $y$.
The three rotated contributions per choice, before division by
$6\cdot128$, sum to at most $6\cdot64$. Thus a 64-bit unsigned
accumulator suffices locally. Multiplying by the orbit and class sizes
and summing uses 128-bit unsigned integers. Even the full ordered
triple count times $6\cdot64$ is less than $2^{108}$.
\end{proof}

\subsection{Pair histogram for the two sphere classes}\label{histogram}
The table below supplies the distance counts used in Section~\ref{shells}. Entry $N_{ij}(d)$ in column $ij$ counts class-$j$
words at distance $d$ from the class-$i$ representative before
shortening. Omitted rows up to 32 vanish. Complementation gives
$N_{ij}(64-d)=N_{ij}(d)$, and reversing ordered pairs gives
$m_iN_{ij}(d)=m_jN_{ji}(d)$.
\begin{center}\small
\begin{tabular}{rrrrrrr}
\toprule
$d$&11&12&13&22&23&33\\
\midrule
0&1&0&0&1&0&1\\
8&112&448&0&40&320&264\\
12&1792&896&7168&5056&5120&9408\\
14&4096&28672&57344&15360&51200&38912\\
16&14924&98560&241920&92220&336640&329084\\
18&86016&602112&2121728&691200&1771520&1863680\\
20&682752&3244416&8422400&3075776&8970240&8792000\\
22&1572864&11010048&33947648&11689984&33710080&33753088\\
24&8255184&39283776&102882304&36316568&102668480&103082168\\
26&11239424&78675968&248184832&86261760&247521280&246765568\\
28&36498944&175725312&459612160&162385280&463498240&463987584\\
30&31137792&217964544&684572672&236361728&676392960&676501504\\
32&60996838&290644480&759653888&270124038&769902080&769507718\\
\bottomrule
\end{tabular}
\end{center}
For example, a class-1 word has 448 class-2 neighbours at distance
eight. The number of ordered pairs of this kind after shortening is
$2m_1\cdot448\cdot56/128$. For each pair, the first rule supplies
32 linear centres at distance 28 from both. With class 4 in the
middle no such centre contributes, since the two bent words
agree in 24 places where the centre differs from them. Nine flips
cannot repair all these positions.

\section{Certifying the two weight optimizations}\label{cert}

\begin{proof}[Proof of Proposition~\ref{ceiling}]
Put $y_i=m_i w_i r_i$ and
$D_k(y)=\sum_{ij}T_{ijk}y_i y_j/(m_i m_j m_k)$.
Writing $u_i=m_i w_i$ gives $Z=\sum_i u_i$ and
$V=\sum_i D_i(y) u_i^3/y_i^2$. H\"older's inequality gives
\[
 \Pi(w,r)\le\left(\sum_i\frac{y_i}{\sqrt{D_i(y)}}\right)^2
 \le L(y)\sum_i\frac{y_i s_i}{D_i(y)},\qquad L(y)=\sum_i y_i/s_i .
\]
The last step uses Cauchy--Schwarz with $s$ fixed at the trial
vector $r$. The variables $w,r$ remain free. All entries of $T$
are positive, so each $D_i$ is positive on the coordinate simplex.
By homogeneity it suffices to check there that
\[
 B\prod_i D_i-L(y)\sum_i y_i s_i\prod_{j\ne i}D_j\ge0 .
\]

Here are the details of the rational check. Expand the left side in
monomials, of total degree six or ten. Start with the coordinate
vectors as vertices. At any simplex with vertices $v_i$ test the
coefficients after substituting $y=\sum_i x_i v_i$. Nonnegative
coefficients certify the simplex. Otherwise bisect a longest edge,
measuring lengths after multiplying the coordinates by
$(3,1,1)$ or $(3,1,1,30,40)$, respectively. Break ties by the
lexicographically last increasing pair of indices. Test both children,
each replacing one endpoint by the midpoint. For instance replacing
$v_i$ by $(v_i+v_j)/2$ amounts to substituting $x_i/2$ for $x_i$
and $x_j+x_i/2$ for $x_j$ in the parent polynomial. Multiplying
all vertices by a common factor of two clears the new denominators.

For three classes there are 161 tests through depth 34, and for five
there are 2613 through depth 76, counting the root at depth zero.
Every terminal simplex passes. The logarithm test gives the stated
upper endpoints.
\end{proof}

\paragraph{AI assistance and review.}
ChatGPT (OpenAI) assisted with mathematical arguments, literature checks,
exposition, proof review and verification code.

\end{document}